\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.18in,includehead]{geometry}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage{url}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Pallet loading with one change in each line capacity},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\res}[2]{\langle #1\rangle_{#2}}

\newcommand{\ind}[1]{[\,#1\,]}
\allowdisplaybreaks[2]
\newcommand{\hor}{\mathsf H}
\newcommand{\ver}{\mathsf V}
\title[Line capacities in pallet loading]{Pallet loading with one change\\ in each line capacity}
\author{Nazeeh Abdul-Hadi}
\date{}
\begin{document}
\begin{abstract}
We study packing identical axis-parallel rectangles in a rectangle
when either orientation is allowed. The five input integers are in binary.
If the long tile side is \(d\) times the short side plus a remainder,
replacing a long side along a line frees space for \(d\) or \(d+1\)
short sides. Suppose the larger increment occurs once on each axis.
We give a polynomial bit-time interval of at most two consecutive
integers for the optimum and exact formulas on several subfamilies.
An exact decision holds whenever the product of the two offsets
has remainder one on division by the larger threshold.
The proof uses the order of tile starts in residue classes. One exceptional class can
split exponentially many groups of starts, and we construct packings
that realize these splits. The certificates give polynomial bit-time
access to any tile. They do not settle the unrestricted complexity
question.
\end{abstract}
\maketitle

\section{Results}

Given positive binary integers \(A,B,u,v,n\), can \(n\) rectangles
of sides \(u,v\) be placed inside an \(A\) by \(B\) rectangle,
with parallel axes, independent quarter turns, arbitrary translations
and disjoint interiors? This is Problem~55 of the Open Problems
Project \cite{TOPP}. Merely listing the tiles can take exponential
space \cite{Marenco}. We give exact decisions in classes where
all five integers and their counterparts after normalization can
be exponentially large in the bit length of the input.

Divide all lengths by \(\gcd(u,v)\), rounding down the wall lengths.
Write \(a<b\) for the resulting tile sides and \(W,H\) for the walls,
in an order chosen below. The reduction is justified in
Section~\ref{change}. Write
\[
 b=da+\lambda,\qquad W=Qb+x,\qquad H=Rb+y ,
\]
with remainders in the usual ranges. Our hypothesis is
\begin{equation}\label{domain}
 0<\lambda<a,\qquad 0\le x,y<a,\qquad
 a\le x+Q\lambda<2a,\qquad a\le y+R\lambda<2a .
\end{equation}
Define the positive thresholds \(p,q\) and nonnegative offsets \(s,t\) by
\begin{equation}\label{thresholds}
 p=\ce{(a-x)/\lambda},\quad q=\ce{(a-y)/\lambda},
 \qquad Q=p+s,\quad R=q+t .
\end{equation}
In particular \(s\lambda,t\lambda<a\).
With \(Q-i\) long sides on a horizontal line, the greatest number
of short sides is \(di+\ind{i\ge p}\), for \(0\le i\le Q\).
There is one change in the additive term. Vertically the threshold
is \(q\). Our results depend only on the five integers
\(p,q,s,t,d\). Order the axes so that
\((p,s)\ge(q,t)\) lexicographically. Put
\begin{equation}\label{counts}
 m=\min\{q,\fl{st/p}\},\qquad e=st-pm,\qquad
 N=dQR+Q+t+m.
\end{equation}

\newpage
\begin{theorem}\label{first}
Under \eqref{domain} the following statements hold.
\begin{enumerate}
\item If \(d=1\) and \(st\ge(p+1)(q+1)\), the optimum is \(N+1\).
In all other cases it is \(N-1\) or \(N\).
\item If \(s<p\) and \(t<q\), the optimum is
\[
 N-\ind{e<\min(m,p-s)} .
\]
\item If \(st\ge pq\) and the first case giving \(N+1\) does not
apply, the optimum is
\[
 N-\ind{e<\min(q,\max(p-s,q-t))} .
\]
\end{enumerate}
\end{theorem}

For example, take a square of side \(425\) and tiles of sides
\(12,25\). Here \(d=2,\ p=q=12,\ s=t=5,\ m=2,\ e=1\).
Area allows 602 tiles. The second part gives 601.

There is a different obstruction when \(s\) crosses \(p\).
For \(st<pq\), write
\begin{equation}\label{quotients}
 s=Kp+z,\qquad zt=jp+e,\qquad
 0\le z<p,\qquad m=Kt+j .
\end{equation}

\begin{theorem}\label{unit}
Suppose \eqref{domain} holds, \(st<pq\) and \(e=1\).
There is a polynomial bit-time decision for every requested count.
In the case \(K\ge1,\ j\ge2\), the optimum is \(N\) if and
only if at least one of \eqref{three}, \eqref{other} holds.
\begin{align}
 &d\ge j,\quad K+1\ge j,\quad d(q-m)+1\ge K+j-1,\label{three}\\
 &p=m+2,\quad j=t-1,\quad d\ge K+1-\ind{p=q}.\label{other}
\end{align}
If both tests fail in this case the optimum is \(N-1\).
\end{theorem}

The remaining cases of Theorem~\ref{unit} use the simpler
tests in Sections~\ref{arrays} and~\ref{decision}.

\begin{example}\label{scalable}
For any \(j\ge2\) take
\[
 t=j+1,\quad p=t^2+1,\quad q=jt+1,\quad
 s=jp-t,\quad a=s+1,\quad b=da+1,
\]
and \(x=a-p,\ y=a-q\). Then \(K=j-1,\ z=p-t,\ m=jt-1\)
and \(e=1\). The optimum is \(N\) exactly for \(d\ge j\).
At \(j=2,\ d=2\) one obtains 575 tiles of sides \(18,37\) in
\(1007\) by \(381\). At \(d=1\) the corresponding count is 304
tiles of sides \(18,19\) in \(521\) by \(201\).
\end{example}

The existence proofs are constructive. In each exact class a
polynomial bit-time verifier accepts a record of \(O(L)\) bits
precisely on affirmative instances, where \(L\) is the total input
length. It can also return any specified tile in polynomial bit
time. No enumeration of the groups or the tiles is needed.

\subsection*{Relation to earlier results}
Comparing the partitions that fit on a line is classical in pallet
loading \cite{Minimum}. Grids, diagonal arrangements and blocks
surrounding a gap have been studied extensively \cite{Martins}.
The line counts here extend the analysis near the short-side grid
in \cite[Sections 12 and 19]{Uniform}. For \(d=1\), that work
already gives the two-count interval and exact decisions including
the second part of Theorem~\ref{first}. We give the arguments needed
here also for that case. For varying \(d\), a group can split across
several starting coordinates. We show how the order of these starts
leads to the alternatives in Theorem~\ref{unit}.
The width reduction in \cite{Period} removes complete periods at
large width. Our proofs use no width lower bound beyond
\eqref{domain}.

\section{Changing lengths and counting samples}\label{change}

Use \(\hor\) for a tile with its long side horizontal and \(\ver\)
for a tile with its long side vertical. Denote their total numbers by
\(X,Y\), respectively. We can use half-open rectangles throughout.

\begin{lemma}\label{paths}
Suppose every list of horizontal side lengths fitting the width
still fits after a change of the tile widths and wall width. Suppose
the analogous condition holds vertically. A packing gives a packing
with the new lengths and the same orientations. With integral new
tile lengths one can use integral coordinates. Every set of tiles
meeting a common horizontal line in the resulting packing has
widths that fit together in the original packing. The corresponding
assertion holds for vertical lines.
\end{lemma}
\begin{proof}
For each pair choose a separating direction and record its order
in the corresponding directed graph. Positive tile lengths make
each graph acyclic. In each direction take the longest path to
each tile, summing the new lengths on the path except at its last
vertex. These two distances are the new coordinates. The path
hypotheses ensure containment and the inequalities on edges give
separation. Tiles on a common horizontal line must have had
horizontal separations chosen for every pair, so their original
widths fit together. The same argument applies vertically.
\end{proof}

After scaling by the gcd all path lengths are integers, so rounding
the walls down is valid. Conversely scale up any packing in the
rounded board. The same lemma shows that boards with the same
two lists of line capacities are interchangeable. Under
\eqref{domain} the line inequalities include
\begin{equation}\label{simple}
 V+dU\le dQ+1\quad\text{on a row},\qquad
 U+dV\le dR+1\quad\text{on a column},
\end{equation}
where \(U,V\) count tiles of types \(\hor,\ver\) on that line.

We first change the short and long lengths to \(1,d\) on each
axis, using walls \(dQ+1,dR+1\). This is valid by the path
argument and gives by area
\[
 n\le dQR+Q+R+\ind{d=1}.
\]
For \(d=1\), equality requires \(st\ge(p+1)(q+1)\). Indeed,
the new board would be full of unit squares. By the original
line capacities each row can contain at most \(s\) tiles of
type \(\hor\), and each column at most \(t\) of type \(\ver\).
Thus \((Q+1)(R+1)\le s(R+1)+t(Q+1)\), as claimed.

For a second change put \(D=dp+1,\ E=dq+1\). Use the dimensions
\begin{equation}\label{scaled}
 \begin{array}{c|cc}
   &\text{width}&\text{height}\\ \hline
   \hor&D&q\\
   \ver&p&E\\
   \text{board}&QD&RE
 \end{array}
\end{equation}
since \(di+\ind{i\ge p}\le\fl{iD/p}\), and similarly for \(q\).
The inequalities \eqref{simple} remain valid for every physical
row and column, even when the new walls would permit longer lists.
We use unit cells and integer coordinates.

Select all columns of a given residue \(i\) modulo \(D\).
These \(Q\) columns form a sample. Each tile of type \(\hor\)
meets one of them, each of type \(\ver\) at most one.
Let \(Y_i\) count the latter hits. Define \(X_j\) by interchanging
axes and types, using \(R\) rows of residue \(j\) modulo \(E\).
The vacancy count at the intersections of two samples is
\begin{equation}\label{table}
 K_{ij}=QR-Y_i-X_j ,
\end{equation}
because a hit in the short direction contributes precisely one
cell there. Define
\[
 \begin{aligned}
 L&=\max_i Y_i,& M&=\max_j X_j,& c&=QR-L-M,\\
 \delta&=DL-pY,& \mu&=EM-qX,& k&=X-dM,\quad \ell=Y-dL .
 \end{aligned}
\]
Here \(c\ge0\) by \eqref{table}. Also \(\delta,\mu\ge0\) since
\(\sum_iY_i=pY,\ \sum_jX_j=qX\). A sample attaining its maximum
will be called clean.

\begin{lemma}\label{sample}
There are at most \(dQR+Q+t+\fl{st/p}\) tiles.
For all remaining assertions of the lemma assume \(n=N\) and
\(e<q\). Then \(c=0\), and there are nonnegative integers \(r,w\) such that
\begin{equation}\label{budget}
 k=Q-r,\qquad \ell=R-w,\qquad
 r+w=q-m,\qquad (p-q)r+\mu+\delta=e,\qquad rw\le\mu+\delta .
\end{equation}
Each clean column sample has \(\mu\) vacant cells and each clean
row sample has \(\delta\). Their intersections are full.
\end{lemma}
\begin{proof}
Summing \eqref{simple} over a clean column sample gives
\(X+dL\le Q(dR+1)\), so \(k\le Q+dc\).
Consequently
\begin{align*}
 p(n-dQR)&=QR-Dc+(p-q)k-\mu-\delta\\
         &\le p(Q+t)+st-Ec-\mu-\delta .
\end{align*}
This proves the bound, and at \(n=N,\ e<q\) gives \(c=0\).
Now \(k\le Q,\ \ell\le R\) by \eqref{simple}. The first four
relations follow by substitution, and the vacancy counts by
summing \eqref{table}.

On a column in a clean sample write \(U,V\) for the line counts
and \(u_0\) for its vacancies. Put \(f=U+dV-dR\). Then
\begin{equation}\label{high}
 V=R-qf-u_0,\qquad U=Ef+d u_0 .
\end{equation}
Since \(u_0\le\mu<q\), the second identity gives \(f\ge0\),
and \eqref{simple} gives \(f\le1\).
Call the column high when \(f=1\) and low otherwise. There are
\(k\) high columns in this sample, by summing \(f\).
The same calculation gives \(\ell\) high rows in a clean row
sample. In particular
\begin{equation}\label{orientation}
 X=Ek+d\mu,\qquad Y=D\ell+d\delta .
\end{equation}
At intersections with the \(R\) sampled rows, a low column has
\(R-u_0\) cells of type \(\ver\), leaving only \(u_0\) of type
\(\hor\). Similarly on a low row. Counting the \(rw\) full
intersections of low lines proves the last inequality.
\end{proof}

Together the two upper bounds give the upper half of
Theorem~\ref{first}(1).
For comparison, a direct area proof of the first bound changes
both tile sides to \(p,D\), and the walls to \(QD,RD+p-q\).
The horizontal test is as before. Vertically
\(i\ge q\) implies \(i+p-q\ge p\), so the extra short
side still fits. Cancelling \(D\) from the area inequality
gives \(pn\le Q(RD+p-q)\).

For later use \eqref{budget} gives
\begin{equation}\label{quadratic}
 r(p-m-r)\le e,\qquad 0\le r\le q-m .
\end{equation}

\subsection{Changing the vertical scale}
When \(r=0\), there is a useful way to separate the different
starting coordinates on a column. Assume \(n=N,\ e<q,\ r=0\).
Starting again from the original packing, take an integer
\(h>2(R+t+q+1)\) and set \(E'=dh+1\). Keep the widths in
\eqref{scaled}. Replace the heights of \(\hor,\ver\) by \(h,E'\)
and use wall height \(H'=RE'+h-q\). For \(0\le i\le R\),
\[
 \fl{\frac{iE'+h-q}{h}}=di+\ind{i\ge q}.
\]
Thus Lemma~\ref{paths} applies and the line restrictions
\eqref{simple} are retained.

\begin{lemma}\label{inflate}
In the changed packing the minimum vacancy counts on column and
row samples are still \(\mu,\delta\). At most \(\delta\) column
residues and \(\mu\) row residues exceed these minima, and any two
minimizing samples have full intersections. Every column of a
minimizing sample contains exactly \(t\) objects when one counts
one per tile of type \(\ver\) and one per vacant cell. In increasing
order the initial heights of these objects have residues
\(0,1,\ldots,t-1\) modulo \(h\).
\end{lemma}
\begin{proof}
Row samples now have \(R+\ind{j<h-q}\) members. The vacancy
table is still additive in the two residues, with \(QR\) in
\eqref{table} replaced by \(Q(R+\ind{j<h-q})\).
From \eqref{orientation} with \(k=Q\) we have
\[
 QH'-hX=(Qt-\mu)E'+\mu,\qquad
 pY=(Qt-\mu)D-\delta .
\]
The count on each column sample is congruent to \(\mu\) modulo
\(E'\), that on each row sample to \(\delta\) modulo \(D\).
The total number of vacancies is \(D\mu+E'\delta\).
Hence the minima occur with the stated exceptions, since
\(\mu<E'\) and \(\delta<D\). The table contains a zero, as a
minimizing column sample has fewer than \(E'\) vacancies.
Additivity gives a zero at each pair of minimizing indices.

For a minimizing column sample the number of \(\ver\) hits is
\(Qt-\mu\). In each of the \(Q\) columns the number of such hits
plus vacancies is congruent to \(H'\equiv t\bmod h\), so at least
\(t\). Summing gives equality everywhere. Up the column each
object adds one modulo \(h\), while every \(\hor\) adds zero.
\end{proof}

We continue to call minimizing samples clean, and all other
residues dirty. Every \(\ver\) meets a clean column because its
width is \(p>\delta\). Hence every such tile starts at a height
\(\alpha h+\gamma\) with \(0\le\gamma<t\). We call \(\gamma\)
its phase and \(\alpha\) its level. If \(\delta=0\), the same is
true of every vacancy.

\section{Starts between consecutive clean cuts}\label{cuts}

Assume the equalities and line conclusions of
Lemma~\ref{sample} with \(e<q\). For this section either keep
\eqref{scaled}, writing \(h=q,\ E'=E\), or use
Lemma~\ref{inflate} when \(r=0\).
The reasoning also applies with axes and types exchanged,
carrying along the established counts and interchanging
\((r,w)\) and \((\mu,\delta)\). No new optimization of the bound
is used after exchanging axes.

At an integer cut \(v\) through row \(v\) let \(P(v)\) count
all \(\ver\) starts at heights at most \(v\). Fix one clean column
sample, and let \(C(v)\) count those starts meeting that sample.
For a clean row residue consider the rows in its sample through
\(v\), where \(v\) has that residue. Denote the number of high
rows in this prefix by \(G(v)\) and the total number of vacant
cells in it by \(T(v)\). These definitions also apply after
the change to \(h\), since the horizontal line calculation
\eqref{high} with axes exchanged uses only the widths.

\begin{lemma}\label{start}
At every clean cut, including negative cuts with zero prefixes,
\begin{equation}\label{prefix}
 P(v)=D G(v)+d T(v),\qquad C(v)=pG(v)+T(v),
 \qquad 0\le T(v)\le\delta .
\end{equation}
In the increasing sequence of clean cuts, \(G\) increases in
unit steps from zero to \(\ell\), with repetitions allowed.
Write \(u_i<v_i\) for the consecutive clean cuts at the
increase from \(i\) to \(i+1\), \(0\le i<\ell\). Then
\begin{equation}\label{spacing}
 v_i-u_i\le\mu+1,\qquad
 v_{i+1}\ge v_i+E',\qquad u_i+E'\le u_{i+1},
\end{equation}
using the last two inequalities when there is a next increase.
The rows \(u_i+E'\) and \(v_{i+1}\) are then both high.
\end{lemma}
\begin{proof}
A \(\ver\) started by \(v\) meets just one row of this prefix,
as its height is \(E'\). On each clean row with \(u_0\) vacancies
and high indicator \(f\) the numbers of \(\ver,\hor\) are
\(Df+d u_0,\ Q-pf-u_0\). The intersections with the column
sample are full. Subtracting the \(\hor\) hits from \(Q\)
therefore gives \(pf+u_0\) hits of \(\ver\). This proves
\eqref{prefix}.

Since \(d\delta<D\), monotonicity of \(P\) gives that of
\(G\) on clean cuts. At the last clean cut the entire
\(\ver\) count is included, since that cut is in the final
\(E'\) rows. Thus \eqref{orientation} gives \(G=\ell\).
At most \(\mu\) residues are dirty, so the distance between
consecutive clean cuts is at most \(\mu+1\le E'\).
As \(G(v)-G(v-E')\le1\), a rise is by one.
In particular \(v_i\) is high. Also
\(G(v_{i+1}-E')\ge i+1\), hence \(v_{i+1}-E'\ge v_i\).
Now \(u_i+E'\) is a clean cut strictly before \(v_{i+1}\)
and after or at \(v_i\), so its value is \(i+1\).
This proves the remaining statements.
\end{proof}

Call the starts in \((u_i,v_i]\) group \(i\). Other starts
need not belong to a group. At least \(p-\delta\) starts in
each group meet the fixed column sample by \eqref{prefix}.
Since their heights differ by at most \(\mu<E'\), the sampled
columns they meet are distinct.

\begin{lemma}\label{charge}
Assume in addition \(e<m\). If \(t<q\), then
\[
 q-w-\mu\le (dw+1)t .
\]
In the other direction, if \(s<p\), then
\(p-r-\delta\le(dr+1)s\).
\end{lemma}
\begin{proof}
Work in \eqref{scaled}. Suppose
\(J=q-w-(dw+1)t>\mu\), so \(t+\mu<q\).
Both \(p-\delta>r\) and \(q-\mu>w\) hold since
\(r,w\le q-m\), \(p\ge q\), and \(\delta,\mu\le e<m\).
This argument applies before either choice of axes.
Choose a start \(y_i=\alpha_i q+\gamma_i\) in each group
on a high sampled column. There are \(t\) objects as in
Lemma~\ref{inflate} on such a column by \eqref{high}, so
\(0\le\gamma_i<t\). Since \(0\le v_i-y_i\le\mu\), we have
\(\fl{v_i/q}=\alpha_i\).
Consequently \(k_i=\alpha_i-di\) is nondecreasing by
\eqref{spacing}. It lies between 0 and \(dw+1\), the latter
by \(y_{\ell-1}\le(R-1)E\) and \(R=q+t<2q\).

For \(1\le b_0\le J\) take the first \(i\) with
\(i-t k_i-\gamma_i\ge b_0\). This index exists because
\(\ell=t+q-w\), and \(i>0\). A strict increase of \(k_i\)
could not give a new maximum. Thus \(k_i=k_{i-1}\) and
\[
 \gamma_i\le z_0=i-tk_i-b_0\le\gamma_{i-1}.
\]
It follows that \(\alpha_i q+z_0\) is strictly between
\(u_i\) and \(v_i\), by \(v_i\ge v_{i-1}+E\).
It is dirty. Modulo \(E\) its residue is
\(q((1+dt)k_i+d b_0)\), since \(dq\equiv-1\).
The multipliers of \(q\) are strictly increasing, positive
and at most
\[
 (1+dt)(dw+1)+dJ=E .
\]
They give \(J\) distinct dirty residues since \(\gcd(q,E)=1\),
a contradiction. The second assertion is the same with the
axes exchanged.
\end{proof}

\begin{lemma}\label{overlap}
Assume \(r=0,\ \delta<p-s\) and \(t>0\).
Then \(\mu\ge q-w\).
\end{lemma}
\begin{proof}
Use the enlarged \(h\) and write \(m_0=q-w\), so that
\(\ell=t+m_0\). Consider consecutive groups \(i,i+1\).
Each of the high rows \(u_i+E'\) and \(v_{i+1}\) has at least
\(p\) intersections of type \(\ver\) in the chosen column
sample. At least \(2p-Q=p-s\) sampled columns are common.
Remove columns hit by starts in \((v_i,u_{i+1}]\).
There are at most \(\delta\) such columns by \eqref{prefix},
as \(G\) has the same value at both ends. A column remains.
On this column the tile at \(u_i+E'\) starts strictly after
\(u_i\) and by \(u_{i+1}\), so starts in group \(i\).
The tile at \(v_{i+1}\) starts strictly after \(v_{i+1}-E'\ge v_i\),
so starts in group \(i+1\). The two phases increase strictly
on the column by Lemma~\ref{inflate}.

Write the first start in group \(i\) as \(y_i=\alpha_i h+\gamma_i\).
Let \(\Gamma_i\) be the phase of the last start there.
The whole group and \(v_i\) lie on level \(\alpha_i\)
since \(t+\mu<h\). The column just found gives
\(\Gamma_{i+1}>\gamma_i\). As before \(k_i=\alpha_i-di\)
is nondecreasing from a nonnegative initial value, and
\(k_i\le dw+1\) since the last start is at most
\((R-1)E'+h-q\) and \(t<h\).

For \(1\le b_0\le m_0\), take the first \(i\) with
\(i-\gamma_i\ge b_0\). It exists, is positive and satisfies
\[
 \gamma_i\le i-b_0\le\gamma_{i-1}<\Gamma_i .
\]
Thus \(\alpha_i h+i-b_0\) is dirty and has residue
\(h(k_i+d b_0)\) modulo \(E'\).
The multipliers are strictly increasing and lie in
\([1,dq+1]\), so these \(m_0\) residues are distinct.
\end{proof}

\begin{proof}[Exclusions in Theorem~\ref{first}]
In part (2) suppose \(e<\min(m,p-s)\) and \(n=N\).
Here \(m<s\) since \(t<q\le p\). If
\(0<r<p-m\), \eqref{quadratic} gives
\(e\ge p-m-1\ge p-s\), a contradiction.
The endpoint \(r=p-m>0\) requires \(p=q\) and \(w=0\).
In that case exchange axes. As \(s\ge t\) before the exchange,
the new \(p-s\) is no smaller. In either case \(r=0\)
and Lemma~\ref{overlap} gives \(\mu\ge m>e\).

In part (3) we have \(m=q,\ r=w=0\) if \(e<q\) and \(n=N\).
If \(e<p-s\), apply Lemma~\ref{overlap}. If \(e<q-t\),
apply it with axes exchanged. The contradiction is
\(\mu\ge q\) or \(\delta\ge p\). In both applications the
positive offset required in the lemma follows from \(st\ge pq\).
\end{proof}

\section{When there is only one exceptional residue}\label{unitproof}

We prove necessity in Theorem~\ref{unit} for \(K\ge1,\ j\ge2\).
Suppose \(N\) tiles fit. We have \(t+2\le m\) and
\(2\le j<t\). We begin in the dimensions of \eqref{scaled}.

\begin{lemma}\label{mixedlow}
If \(r>0\), then \eqref{other} holds.
\end{lemma}
\begin{proof}
If \(w=0\), Lemma~\ref{overlap} with axes exchanged gives
\(\delta\ge p-r\ge m\), since \(\mu\le1<q-t\).
This is impossible. Thus \(rw\le\mu+\delta\le1\) gives
\(r=w=1\), \(\mu+\delta=1\), and \(p=q=m+2\).

Suppose first that \(\mu=0\). Choose one clean column sample.
Its single low column has no horizontal tiles. Every row sample
is clean, so the low row in each one uses its entire vacancy
allowance of one to account for the vertical hit at the low
column. Indeed on a low row the number of vertical hits in
the chosen sample equals its vacancy count. Each high row
has zero vacancies and \(p\) vertical hits, one at the low
column. Thus in \eqref{prefix}, counting starts on only the
\(Q-1\) high columns replaces \(C(v)\) by \((p-1)G(v)\).
This identity holds at every cut. The high columns have
\(t<q\) vertical starts each with residues \(0,\ldots,t-1\)
modulo \(q\), as they have no vacancies. Summing the
increments at phase zero gives \(p-1\mid Q-1\), or
\(p-1\mid s\). Since
\(s=(K+1)p-(p-z)\), and both \(K+1\) and \(p-z\)
lie in \([1,p-1]\), we get \(p-z=K+1\).
Using \(p=m+2\) gives
\[
 (t-j)p-1=(p-z)t=(K+1)t=p+(t-j)-2,
\]
hence \(t-j=1\).
Lemma~\ref{charge} now gives
\((K+1)t=q-1\le(d+1)t\), proving \eqref{other}.

If instead \(\delta=0\), apply the same high-line argument
after exchanging axes. On the \(R-1\) high rows of a clean
row sample, the number of horizontal starts at each residue
modulo \(p\) is divisible by \(p-1\). Each such row has
\(s\) horizontal tiles, with start residues
\(0,\ldots,s-1\) read modulo \(p\), since it has no vacancies.
As \(0<z<p\), both \(K(R-1)\) and \((K+1)(R-1)\)
occur as counts. This requires \(p-1\mid R-1\), contrary
to \(0<t<p-1\) and \(R=p+t\).
\end{proof}

For the rest of the section assume \(r=0\), so
\(\mu+\delta=1\). Use the large \(h\) of
Lemma~\ref{inflate}, with \(\ell=t+m=(K+1)t+j\).

\begin{lemma}\label{oneexception}
If \(\mu=0\), then \(p=m+2,\ j=t-1,\ d\ge K+1\).
\end{lemma}
\begin{proof}
Suppose \(\mu=0,\ \delta=1\). All row residues are clean.
In a fixed clean column sample each of the \(t\) phases occurs
on exactly \(Q\) starts by Lemma~\ref{inflate}. Write \(l_\gamma\)
for the number of unit increases of \(G\) at rows of phase
\(\gamma\). An increase uses at least \(p-1\) sampled starts by
\eqref{prefix}. As every increase requires a start,
\[
 (p-1)l_\gamma\le Q=(K+1)p+z,\qquad
 \sum_{\gamma=0}^{t-1}l_\gamma=(K+1)t+j .
\]
It follows that \(p-z\le K+2\).

In fact the last inequality requires \(t-j=1\).
To see this write \(v=t-j\). Then
\((p-z)t=vp-1\), with \(p\ge Kt+j+1\).
For \(v\ge2\) we have
\[
 vp-1-(K+2)t\ge ((v-1)K-2)t+v(j+1)-1>0,
\]
where the only negative coefficient of \(t\) occurs at
\(v=2,\ K=1\), with \(t=j+2\). For \(v=1\) the same bound
on \(p\) gives \(p-z\ge K+1\), using integrality.

If \(p-z=K+2\), then \(Q=(K+2)(p-1)\), so all but one of the \(t\) phases have
\(l_\gamma=K+2\). At such a phase every increase must use
exactly \(p-1\) sampled starts, and all other cuts there use
zero. By \eqref{prefix}, every nonempty batch of starts at
such a phase must decrease \(T\) by one. Indeed with
\(\Delta G=0\), zero sampled starts would give
\(\Delta T=0\) and hence no starts at all.
The very first starts have phase 0 and the last have phase
\(t-1\), since every \(\ver\) meets some clean column and
on each such column the phases are \(0,\ldots,t-1\).
Neither of these two batches can decrease \(T\).
Before the first it is 0, and at the last \(P=Y=D\ell+d\)
forces \(T=1\). This requires two exceptional phases.
We conclude \(p-z=K+1\), giving \(p=(K+1)t+1=m+2\).

For the last inequality choose the \(t\) phases in turn.
The total number of starts of phase \(i\), over all physical
columns and counting each tile once, is \(dQ+l_i\) since
\(P(v)=dC(v)+G(v)\) at every cut. Although the dirty columns
need not follow the phase rule, a column with \(U\) horizontal
and \(V\) vertical tiles has
\(L=dR+1-U-dV\ge0\). At residue \(i\) modulo \(h\),
it has room for at most \(1+L\) starts. Indeed the column
has \(dR+2\) cells there, and its tiles use one per horizontal
tile and \(d\) per vertical tile, plus one for each vertical
start at that residue. The sum of \(L\) over the width
is \(d\) by \eqref{orientation} and \(r=0,\delta=1\).
It follows that \(p(dQ+l_i)\le QD+d\). Some \(l_i\)
is at least \(K+2\), giving \(d\ge p-z=K+1\).
\end{proof}

It remains to handle \(\mu=1,\ \delta=0\).

There are now \(D\) vacancies in all, one per column sample.
For each \(0\le i<t\), let \(g_i\) be the number of vacancies
of phase \(i\) and \(A_i\) the number of \(\ver\) starts in that
phase. Each physical column supplies one object in each phase.
Thus
\begin{equation}\label{perphase}
 p A_i+g_i=QD,\qquad g_i\equiv z\pmod p,\qquad
 \sum_i g_i=D .
\end{equation}
As \(zt=pj+1\), we have \(z>0\), so
\(D\ge tz=pj+1\), giving \(d\ge j\). In particular every
\(g_i\) lies strictly between 0 and \(D\).

\begin{lemma}\label{split}
The \(\ver\) starts occur on \(\ell\) levels, \(D\) starts on
each, with differences of at least \(d\) between successive
levels. For some \(u_0\), the levels
\[
 u_0,\ u_0+d,\ \ldots,\ u_0+d(t-2)
\]
each have starts at two phases. On level \(u_0+di\) the two
phases are \(i,i+1\). On every other occupied level the starts
have a single phase.
\end{lemma}
\begin{proof}
On a full row the number of \(\ver\) tiles is either zero or
\(D\) by the row form of \eqref{high}.
The row at \(\alpha h+h-1\) counts starts on exactly the
levels \(\alpha-d+1,\ldots,\alpha\), interpreting negative
levels as empty. Indeed all starts have phase less than \(t\),
and the vertical length is \(dh+1\).
For \(0\le\alpha\le dR\) this row is in the board and full.
These tests include every starting level since the last start
is at most \(H'-E'\). Inducting on \(\alpha\) proves the first
assertion, using \(Y=D\ell\).

The vacancies lie in a single row residue modulo \(E'\)
by Lemma~\ref{inflate}. The row \(\alpha h+i\) has residue
\((\alpha-di)h\). Over all vacancies the values of
\(\alpha-di\) vary by less than \(E'\), by our choice of \(h\).
They are therefore equal to one integer \(u_0\).
The vacancies of phase \(i\) are all on the row at height
\((u_0+di)h+i\). These \(t\) rows differ successively by \(E'\).

At an arbitrary cut \(v\), let \(T(v)\) again count vacancies
through that cut on its row sample. Regardless of cleanliness,
\[
 P(v)\equiv d T(v)\pmod D
\]
by the row length equation, summed through \(v\).
As \(T\) on the exceptional sample passes through the strictly
intermediate values \(g_0,\ g_0+g_1,\ldots,\sum_{i=0}^{t-2}g_i\)
and \(\gcd(d,D)=1\), the only cuts with \(P\) not a multiple
of \(D\) are precisely these first \(t-1\) vacancy rows.
All previous levels contributed multiples of \(D\).
Consequently each of these levels has a split exactly at the
indicated cut, proving the claim.
\end{proof}

Call a group at one level pure if its starts have one phase.
For \(0\le i\le t-2\) write \(b_i\) for the number of early
starts at the \(i\)th split, those in phase \(i\).
Set \(b_{-1}=D,\ b_{t-1}=0\).
The split groups contribute \(D+b_i-b_{i-1}\) starts
of phase \(i\), also at the endpoints.
Write
\[
 v_i=\frac{zD-g_i}{p},\qquad A_i=(K+1)D+v_i.
\]
Here \(0<v_i<D\) and \(\sum_i v_i=jD\).
The difference \(b_i-b_{i-1}\) is therefore \(v_i\)
or \(v_i-D\). Call the latter event a decrease. By telescoping
there are \(j+1\) decreases including \(0,t-1\). In particular
there are exactly \(K+1\) pure groups in each of the two end
phases.

\begin{lemma}\label{lanecount}
Let \(I\) be the number of pure groups of phase 0 before the
split groups, and \(J\) the number of pure groups of phase
\(t-1\) after them. Then
\[
 I\ge j,\qquad I+J\ge K+1+j .
\]
\end{lemma}
\begin{proof}
Just before the first split, label each physical column by
the number of its \(\ver\) starts on earlier levels.
Let \(F_i\) be the number of columns labelled \(i\).
No vacancy has yet occurred. At a pure group of phase \(i\),
exactly \(pD\) columns move from label \(i\) to \(i+1\).
It follows that each \(F_i\) for \(i>0\) is a multiple of \(pD\)
and \(\sum_{i>0}F_i=IpD\).

For a decrease at \(i\le t-2\), consider the late starts in
the split at \(i\). They use \(p(D-b_i)\) distinct columns
at phase \(i+1\). Besides columns already labelled \(i+1\),
a column can reach that phase by a previous split only through
a start of phase \(i\), or through a vacancy of that phase.
Only the late part of split \(i-1\) could supply such a start
before this group, and its width is \(p(D-b_{i-1})\).
The early starts in the current group occupy columns disjoint
from its late starts. Counting also all \(g_i\) vacancies gives
\[
 F_{i+1}\ge p(b_{i-1}-b_i)-g_i=(p-z)D>0 .
\]
Thus \(j\) of the labels \(1,\ldots,t-1\) each require at
least \(pD\) columns, so \(I\ge j+F_t/(pD)\).
The pure groups of phase \(t-1\) before the splits number
\(F_t/(pD)\), which gives \(J=K+1-F_t/(pD)\).
\end{proof}

Finally, two consecutive pure groups whose phases do not
increase must have starting levels at distance at least \(d+1\).
Indeed, at distance \(d\) a row would see both groups,
so exactly \(2D\) vertical tiles, as no third level can reach
that row. Its vacancy count is a multiple of \(D\) by the row
length equation. It is positive since a full row has at most
\(D\) vertical tiles, but each \(g_i<D\). This proves the
spacing assertion.

Between successive pure groups of phase 0 before the splits
there is at least one such extra level. The same holds between
successive pure groups of phase \(t-1\) after them.
Thus at least \(I+J-2\) levels are needed in addition to
\(d\ell\). There are only \(dR+1\) levels available for
the disjoint runs of length \(d\), since the last starting
level is at most \(d(R-1)+1\). We obtain
\[
 K+1\ge I\ge j,\qquad
 d(q-m)+1=dR+1-d\ell\ge I+J-2\ge K+j-1 ,
\]
completing the necessity proof.

\section{Arrays and staggered regions}\label{arrays}

We return to the original normalized dimensions. In a grid the
two counts always mean columns and rows, respectively. Omit
empty grids. We use the following variant of a balanced array
\cite[Section 12]{Uniform}, allowing a distinguished occurrence
of one orientation to carry a different number of copies.

\begin{lemma}\label{balanced}
Fix \(0\le\theta\le1\), let \(F(i)=\fl{i\theta}\) and
write \(B_i=F(i+1)-F(i)\). On a rectangular array of positions
\((i,j)\), starting with \((0,0)\), use a block of type
\(\hor\) if \(B_{i+j}=1\), otherwise a block of type \(\ver\).
A block consists of \(d\) tiles side by side in the short
direction. One may mark the \(J\)th \(\ver\) in each row, or
the \(J\)th \(\hor\) in each column, and use a single tile in
each marked block. Set
\[
 v=i-F(i+j)+F(j),\qquad u=F(i+j)-F(i).
\]
Let \(M(v)\) indicate that a vertical mark has been specified
and \(v\ge J\), and \(L(u)\) indicate the corresponding event
for a horizontal mark. The origins
\[
 \big(ib-v\lambda-(d-1)aM(v),\
      jb-u\lambda-(d-1)aL(u)\big)
\]
give disjoint interiors. Each row has width equal to the sum of
its block widths and each column has height equal to the sum of
its block heights.
\end{lemma}
\begin{proof}
The integers \(v,u\) count preceding vertical blocks in the
row and preceding horizontal blocks in the column. Thus
neighbors on a line fit consecutively. At a fixed column
index the vertical prefix counts in different rows differ by
at most one, by the floor formula. Compare the right edge in
one row to a left edge \(k\ge1\) further indices along in
another row. The difference in the prefix counts is at most
\(k+1\). The horizontal clearance is therefore at least
\[
 kb-(k+1)\lambda-(d-1)a\ge a-\lambda>0 .
\]
The same holds vertically. Only adjacent diagonals remain.
For \((i,j)\) and \((i+1,j+1)\) to overlap, both prefix counts
at the shared indices would have to increase strictly, requiring
\[
 B_j>B_{i+j+1},\qquad B_{i+j+1}>B_i .
\]
For \((i,j)\) and \((i+1,j-1)\) the corresponding inequalities
are \(B_{i+j}>B_{j-1}\) and \(B_i>B_{i+j}\).
Both are impossible for binary increments.
\end{proof}

\begin{proposition}\label{base}
Under \eqref{domain} there is a packing of
\(dQR+Q+t+g\) tiles, where
\[
 g=\min\{q,\fl{st/(p+1)}\}.
\]
In the case \(d=1,\ st\ge(p+1)(q+1)\) there is a packing
of \((Q+1)(R+1)\) tiles.
\end{proposition}
\begin{proof}
For the first assertion take \(Q+1\) columns and \(t+g\)
rows, marking occurrence \(p+1\) of \(\ver\) in each row.
Take \(\theta=s/(Q+1)\). There are exactly \(p+1\)
vertical blocks per row and at least \(g\) horizontal blocks
per column, since \((t+g)s\ge g(Q+1)\).
The array has width at most \(Qb+a-p\lambda\le W\)
and height at most \(tb+dga\).
Above it place \(Q\) columns and \(d(q-g)+1\) rows of
\(\hor\), since \(a-q\lambda\le y\). The count is
\[
 (t+g)(dQ+1)+Q(d(q-g)+1)=dQR+Q+t+g .
\]
For the second assertion use \(Q+1\) columns, \(R+1\) rows
and slope \(s/(Q+1)\) with no marks. Every row has \(s\)
horizontal blocks. Every column has at most \(t\) vertical
blocks because \(st\ge(p+1)(q+1)\). The line capacities suffice.
\end{proof}

In the chosen order \(m\le q\le p\). Since \(st=mp+e\),
we have \(g=m-\ind{e<m}\). This completes the two-count
interval of Theorem~\ref{first}.

\begin{proposition}\label{frame}
Take either order of axes. Suppose \(0<s\le p,\ 1\le m\le q\)
and \(st\ge pm+p-s\). Then \(dQR+Q+t+m\) tiles fit.
\end{proposition}
\begin{proof}
Here and in the construction below \(m\) denotes a desired
gain parameter, without the order requirement of \eqref{counts}.
Let
\[
 L=\max(sb,(ds+1)a),\qquad U=tb+\max(mb,(dm+1)a).
\]
Use the following grids.
\[
 \begin{array}{c|c|cc}
 \text{type}&\text{origin}&\text{columns}&\text{rows}\\ \hline
 \ver&(0,0)&ds+1&t\\
 \hor&(0,tb)&s&dm+1\\
 \ver&(sb,U-mb)&D&m\\
 \hor&(0,U)&Q&d(q-m)
 \end{array}
\]
At \((L,0)\) use an array of \(p\) columns and \(t+1\) rows
of slope \(s/p\), marking the \((m+1)\)st \(\hor\) of each
column. It exists since \((t+1)s\ge p(m+1)\).
The width is \(pda+s\lambda\), and the height is at most
\(tb+a-m\lambda\le U-mb\).
This gives separation on the right. The other separations follow
from \(L\ge sb,\ U-mb\ge tb\) and the displayed coordinates.
For containment, \(W-sb\ge\max(pb,Da)\),
\(L+pda+s\lambda\le W\), and
\(H\ge U+d(q-m)a\), by \eqref{thresholds} and \(m\le q\).
Together with the \(p(dt+1)\) array tiles this gives the claim.
\end{proof}

\begin{proof}[Attainments in Theorem~\ref{first}]
If \(e\ge m\), Proposition~\ref{base} suffices.
In part (2), for \(e<m\) and \(e\ge p-s\), apply
Proposition~\ref{frame}. In part (3) with \(e<q\), at least
one of \(s\le p,\ t\le q\) holds, since otherwise \(st-pq>q\).
Use that axis first and apply Proposition~\ref{frame} with
the gain parameter equal to the other threshold. This is
valid when \(e\ge\max(p-s,q-t)\).
\end{proof}

\subsection{Shifting a sequence of regions}

\begin{proposition}\label{stairs}
Allow either order and take \(1\le m\le q,\ 0\le e=st-pm<p\),
\(e<m\). Write \(s=Kp+z,\ 0\le z<p\). The count
\(dQR+Q+t+m\) fits if
\begin{equation}\label{stairtest}
 m-e\le (d(q-m)+1)t,\qquad
 \big(m-e\le Kt\ \text{or}\ e\ge p-z\big).
\end{equation}
\end{proposition}
\begin{proof}
In the first alternative put \(l=\ce{(m-e)/t}\). Otherwise
put \(l=K\). We have \(l\le K\) and \(lt\le m\)
since \(Kt\le m\). Set \(s'=s-lp,\ m'=m-lt\).
The last region uses Proposition~\ref{base} with \(s',m'\)
in the first alternative, since \(s't=pm'+e\) and \(e\ge m'\).
In the other alternative \(m'>e\) and \(s'=z\ge p-e\),
so use Proposition~\ref{frame}. This describes the entire
construction if \(l=0\).

For \(l>0\) let \(\Delta=a-p\lambda>0\), since \(p\le s\).
The first \(l\) regions have base widths \(pb\), the last has
base width \((p+s')b\). For region \(i<l\) start at \(x_0=ipb\)
and put \(u_0=i(dt+1)\). Below height \(u_0a\) use \(p\)
columns of horizontal tiles shifted right by \(\Delta\).
At \((x_0,u_0a)\) use \(D\) columns by \(t\) rows of
vertical tiles. Their width is \(pb+\Delta\).
Above them use \(p\) unshifted columns of horizontal tiles
with \(dq+1-u_0\) rows. The count exceeds \(p(dR+1)\)
by \(t\).

In the last region insert \(l(dt+1)\) shifted horizontal rows
below the indicated construction and remove as many unshifted
rows at its top. The supply of top rows suffices, since
\[
 l(dt+1)\le d(q-m')+\ind{m-e\le Kt}.
\]
Indeed in the first alternative \(l\le d(q-m)+1\), and
in the second \(l< (m-e)/t\le d(q-m)+1\).
No middle parts with extended widths overlap in height,
because \(tb<(dt+1)a\). At any height unshifted base intervals
precede at most one extended interval, followed by shifted
intervals. The final coordinate is at most \(Qb+\Delta\le W\).
Adding the counts proves the result.
\end{proof}

\begin{corollary}\label{capacity}
Suppose \(p\ge q,\ st<pq,\ s\ge p,\ e<m\).
Then \(m-e\le(d(q-m)+1)t\) is necessary for \(N\).
If \(e\ge\min(j,p-z)\), this inequality is also sufficient.
\end{corollary}
\begin{proof}
We have \(t<q\). Lemma~\ref{charge} gives
\(m+r-\mu\le (d(q-m-r)+1)t\), and \(\mu\le e\).
For sufficiency use \(m=Kt+j\) in \eqref{stairtest}.
\end{proof}

\begin{example}\label{ratio}
For \(a=10,\ b=10d+1,\ W=5b+6,\ H=12b+7\), the parameters
are \(p=4,\ q=3,\ s=1,\ t=9,\ m=2,\ e=1\).
Here \(N=60d+16\). At \(d=1\), \(r\le1\) by \eqref{budget}.
If \(r=0\), Lemma~\ref{charge} would require \(4-\delta\le1\).
If \(r=1\), then \(\delta=0\) and \(3\le2\) would be required.
Hence the optimum is 75. When \(d\ge2\), after exchanging axes,
Proposition~\ref{stairs} with gain parameter 3 and remainder 0
gives \(N\).
\end{example}

\section{Constructing the split groups}\label{realize}

The construction for Theorem~\ref{unit} works also with a
larger remainder.

\begin{proposition}\label{splitbuild}
Assume \eqref{domain}, \(st<pq,\ K\ge1,\ 0<e<j\) in
\eqref{quotients}. Suppose
\begin{equation}\label{waveconditions}
 de\ge j,\qquad K+1\ge j,\qquad d(q-m)+1\ge K+j-1 .
\end{equation}
Then \(N\) tiles fit.
\end{proposition}

\begin{proof}
Write \(\Delta=a-p\lambda>0\), using \(p\le s\).
We have \(Da=pb+\Delta\). As in
Proposition~\ref{stairs}, start with \(K+1-j\) regions of
base width \(pb\), each contributing \(p(dR+1)+t\).
It remains to specify the last region. Put
\[
 Q_0=jp+z,\qquad n_0=(K+1-j)(dt+1).
\]
Below height \(n_0a\) use \(Q_0\) shifted columns of \(\hor\)
with \(n_0\) rows. Above them work in local horizontal
coordinates in \([0,Q_0b+\Delta)\). The earlier regions are
already unshifted there. We explain how to use the remaining
\(dR+1-n_0\) levels. A level has nominal height \(a\).

\subsection*{The indices}
Define
\[
 b_{-1}=D,\qquad b_i=\res{dz(i+1)}{D}\quad(0\le i\le t-2),
\]
where residues are least nonnegative. Since \(0<e<j\le z\)
and \(de\ge j\),
\[
 dz(t-1)=jD-d(z-e)-j,\qquad 0<d(z-e)+j<D .
\]
Thus there are exactly \(j\) decreases \(b_i<b_{i-1}\)
in this range. Their indices, with an extra endpoint, are
\[
 i_0=0,\qquad i_l=\fl{\frac{lD-1}{dz}}
 \quad (1\le l<j),\qquad i_j=t-1 .
\]
For \(0\le l<j\) put
\[
 F_l=i_l+1,\qquad G_l=i_{l+1}.
\]
Both are strictly increasing lists in \([1,t-1]\).
In particular \(F_0=1,\ G_{j-1}=t-1\).

\subsection*{How to read a step}
Start at nominal level \(n_0\). The bottom of a block of phase
\(i\) at nominal level \(\alpha\) is at
\(\alpha a+i\lambda\). An ordinary step of \(d\) levels has
\(D\) vertical tiles and \(Q_0-p\) columns of \(d\) horizontal
tiles each. A horizontal block ends at its starting phase on
level \(\alpha+d\), while a vertical tile ends one phase higher.
All blocks are side by side in the specified order, starting
at the left end. A free level has \(Q_0\) columns of one
horizontal tile each and a horizontal gap of width \(\Delta\)
at a specified position. As \(t\lambda<a\), steps separated
by at least one intervening level cannot overlap.

\subsection*{The initial steps}
Think of \(z\) horizontal columns followed by \(j\) intervals
of \(p\) columns each, indexed \(0,\ldots,j-1\) from left to
right. Take the intervals in order \(j-1,\ldots,0\).
For interval \(l\) use \(F_l\) consecutive ordinary steps.
In that interval replace its \(p\) columns by \(D\) vertical
tiles in each step, at phases \(0,\ldots,F_l-1\) successively.
To its left all horizontal columns have phase 0 and to its right
interval \(k>l\) has phase \(F_k\).
After finishing \(l>0\), use a free level with its gap immediately
before interval \(l\). The columns before the gap retain phase
0, and the others use the phases already reached.
The gap leaves room for the next interval to extend by
\(\Delta\). At entry to this free level the completed interval
has the same right endpoint as its horizontal successor and
contains that successor's horizontal projection. At exit the
new vertical interval uses its former base together with the
gap. These containments and the matching phases give separation.

\subsection*{The middle steps}
For \(0\le i\le t-2\) use one ordinary step with the following
five parts in order. Each horizontal column has \(d\) tiles.
\begin{enumerate}
\item For each \(l\) with \(G_l\le i\), in increasing order,
use \(p\) horizontal columns of phase \(G_l\).
\item Use \(b_i\) vertical tiles of phase \(i\).
\item Use \(z\) horizontal columns of phase \(i+1\).
\item Use \(D-b_i\) vertical tiles of phase \(i+1\).
\item For each \(l\) with \(F_l>i+1\), in increasing order,
use \(p\) horizontal columns of phase \(F_l\).
\end{enumerate}
The two lists account for \(j-1\) intervals in all.
The formulas allow \(b_i=0\).

\subsection*{The final steps}
Now put the \(j\) intervals first and the \(z\) columns last.
In decreasing order of \(l\), use \(t-G_l\) ordinary steps
in interval \(l\), again with \(D\) vertical tiles in place
of its \(p\) columns. Their successive phases are
\(G_l,\ldots,t-1\). To the left interval \(k<l\) has phase
\(G_k\), and to the right all columns have phase \(t\).
After \(l>0\) take a free level with the gap before interval
\(l\), retaining all phases reached. Separation through such
a level follows by the same containments as for the initial steps.

\subsection*{Checking the joins}
The phases at the top of each middle step and the bottom of
the next one are nondecreasing along the width. This is also
true at entry to and exit from the middle steps. It suffices
that the old width through each phase be at least the new width
through that phase. This means that at any horizontal position
the lower step ends at a phase no greater than the phase where
the upper step begins.

At entry the two widths agree except through phase 0, where
the old width exceeds the new by \(zb-b_0a=z\lambda\).
For entry to middle step \(i\), \(1\le i\le t-2\), they agree
except through phase \(i\). Indeed the earlier \(G_l<i\)
and the later \(F_l>i+1\) are unchanged. There is an additional
interval at phase \(i\) in the new list exactly when
\(c_i=\ind{b_i<b_{i-1}}=1\), in which case an interval of
phase \(i+1\) leaves the old list. The difference through \(i\)
is
\[
 (z-pc_i)b+(b_{i-1}-b_i)a
 =z\lambda+c_i\Delta>0.
\]
At exit the only difference is through phase \(t-1\), namely
\[
 zb+(b_{t-2}-D)a=z\lambda+(de-j)a>0 .
\]
This checks all joins in the original units. Filling the
unused levels at the top with horizontal tiles of phase \(t\)
is valid since \((dR+1)a+t\lambda\le H\).

\subsection*{Number of levels and tiles}
The number of ordinary steps is
\[
 S=\sum_{l=0}^{j-1}(F_l+t-G_l)+t-1=jt+j .
\]
They and the \(2(j-1)\) intervening free levels fit because
\[
 n_0+dS+2(j-1)=d(t+m)+K+j-1\le dR+1 .
\]
Each ordinary step contributes \(dQ_0+1\) tiles instead of
\(dQ_0\). The final region contributes \(Q_0(dR+1)+S\).
The earlier regions gain \((K+1-j)t\) tiles, giving \(N\)
as required.
\end{proof}

This proves sufficiency of \eqref{three} in Theorem~\ref{unit}.

\begin{example}\label{two}
For \(W=519,\ H=250,\ a=13,\ b=27\), one gets
\(p=7,\ q=6,\ s=12,\ t=3,\ K=1,\ z=5,\ j=2,\ e=1\).
Here \(D=15,\ (b_0,b_1)=(10,5)\),
\((F_0,F_1)=(1,2)\) and \((G_0,G_1)=(1,2)\).
The two middle steps each split 15 vertical tiles between
two phases. Proposition~\ref{splitbuild} attains the upper
bound of 369.
Figure~\ref{fig:two} shows a shorter realization.
\end{example}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.72pt,y=.72pt]
\definecolor{gridink}{RGB}{35,55,64}
\definecolor{longh}{RGB}{207,227,231}
\definecolor{longv}{RGB}{238,202,148}
\newcommand{\packblock}[7]{%
 \begin{scope}[shift={(#1,#2)}]
 \fill[#7] (0,0) rectangle ({#3*#5},{#4*#6});
 \foreach \x in {0,...,#5} {
   \draw[gridink,line width=.22pt] ({#3*\x},0) -- ({#3*\x},{#4*#6});}
 \foreach \y in {0,...,#6} {
   \draw[gridink,line width=.22pt] (0,{#4*\y}) -- ({#3*#5},{#4*\y});}
 \draw[gridink,line width=.58pt] (0,0) rectangle ({#3*#5},{#4*#6});
 \end{scope}}
\newcommand{\lowerpack}{%
 \packblock{0}{0}{27}{13}{5}{7}{longh}
 \packblock{135}{0}{27}{13}{7}{5}{longh}
 \packblock{324}{0}{13}{27}{15}{2}{longv}
 \packblock{330}{54}{27}{13}{7}{5}{longh}
 \packblock{135}{65}{13}{27}{15}{1}{longv}
 \packblock{0}{91}{13}{27}{10}{1}{longv}
 \packblock{130}{92}{27}{13}{5}{2}{longh}
 \packblock{265}{92}{13}{27}{5}{1}{longv}}
\lowerpack
\begin{scope}[shift={(519,237)},rotate=180]
 \lowerpack
\end{scope}
\packblock{0}{237}{27}{13}{19}{1}{longh}
\draw[gridink,line width=.75pt] (0,0) rectangle (519,250);
\draw[gridink] (0,-6) -- (0,-14) (519,-6) -- (519,-14)
 (0,-10) -- (519,-10) node[midway,fill=white,inner xsep=5pt] {\small \(519\)};
\draw[gridink] (-6,0) -- (-14,0) (-6,250) -- (-14,250)
 (-10,0) -- (-10,250) node[midway,fill=white,rotate=90,inner xsep=5pt] {\small \(250\)};
\end{tikzpicture}
\caption{The 369-tile packing of Example~\ref{two} using
Proposition~\ref{symmetric}. The lower eight grids contain
175 tiles. A half-turn in the rectangle of height 237
gives the next 175, and the last row contains 19.
Thin lines separate tiles, heavy lines separate grids.}
\label{fig:two}
\end{figure}

\subsection{A shorter certificate for two splits}

The following symmetric layout will also be useful for formal
verification. Its two middle steps may distribute vacancies
differently from the general construction.

\begin{proposition}\label{symmetric}
Suppose \eqref{domain} holds, \(p\ge q\ge6,\ d\ge2,\ t=3\)
and \(s=p+z\) with \(2p<3z<3p\).
The optimum is \(dQR+Q+8\), with a certificate of 17 grids.
\end{proposition}
\begin{proof}
Here \(m=5\). Put \(Y=da,\ P=pb,\ Z=zb,\ T=Da,\ U=dza\),
\(V=T-U\), \(C=4Y+a+\lambda\) and \(W_0=P+Z+T\).
Place the following eight boxes, with the indicated tile type.
\[
\begin{array}{c|rr|rr}
 &x&y&\text{width}&\text{height}\\ \hline
 \hor&0&0&Z&3Y+a\\
 \hor&Z&0&P&2Y+a\\
 \ver&P+Z&0&T&2b\\
 \hor&Z+T&2b&P&2Y+a\\
 \ver&Z&2Y+a&T&b\\
 \ver&0&3Y+a&U&b\\
 \hor&U&3Y+a+\lambda&Z&Y\\
 \ver&U+Z&3Y+a+\lambda&V&b
\end{array}
\]
All sides are divisible by their tile dimensions. Comparing
endpoints gives separation using \(P\le T,\ U\le Z\) and
\(2\lambda\le a\). The boxes fit in width \(W_0\).
All end at heights at most \(C\) except the fourth and eighth,
which end at \(C+\lambda\) and start at or to the right of
\(W_0/2\), since
\[
 2(U+Z)-W_0=(d(3z-2p)-1)a-(p-z)\lambda>0 .
\]
Thus we may also place their eight images under a half-turn
of the rectangle \(W_0\) by \(2C+\lambda\).
Each half contains \(Q(4d+1)+4\) tiles.
At the top add \(Q\) columns of \(d(q-5)-1\) horizontal
tiles. The width is at most \(Qb+a-p\lambda\), the height
\(Rb+a-q\lambda\), giving the claimed packing and count.
\end{proof}

\subsection{A sequence of replacements at the last phase}\label{lastphase}

The second line of Theorem~\ref{unit} has a different construction.
Set \(P=K+1\). Its two equalities give
\[
 p=Pt+1,\qquad z=p-P,\qquad s=P(p-1),\qquad q\in\{p-1,p\}.
\]
First suppose \(q=p-1\), so \(d\ge P\) by \eqref{other}.
Use width \(Qb+\Delta\), where \(\Delta=a-p\lambda>0\),
and height \(H_0=(dR+1)a+t\lambda\).
We have \(Da=pb+\Delta\) and \(Ea=qb+\Delta+\lambda\).

On the left, place \(D\) columns of \(t-1\) vertical tiles
at the origin. Above them, use groups indexed by
\(0\le i<p\), from right to left. Put
\[
 x_i=(p-1-i)b,\qquad y_i=(t-1)b+(1+di)a .
\]
Use these three grids for group \(i\), omitting the last one
for \(i=p-1\).
\[
 \begin{array}{c|c|cc}
 \text{type}&\text{origin}&\text{columns}&\text{rows}\\ \hline
 \hor&(x_i,(t-1)b)&1&1+di\\
 \ver&(x_i,y_i)&d&1\\
 \hor&(x_i-\lambda,y_i+b)&1&d(p-1-i)
 \end{array}
\]
Each group ends at height \(H_0\) since \(R=p-1+t\).
Its horizontal interval shifts left by \(\lambda\) after
the shorter run of \(d\) vertical tiles. That run is of width
\(b-\lambda\). By the time of the shift the next group on
the left has reached its own shorter run, since
\(y_{i+1}=y_i+da<y_i+b\). Thus adjacent groups are separated,
and nonadjacent ones are separated since \(\lambda<b\).
The left part extends to at most \(pb+\Delta\) and from
height \(y_0\) on to at most \(pb-\lambda\).

For the right part put
\[
 u=dt+2-P,\quad u_l=u+l(dt+1),\qquad
 X_l=pb-\lambda+(P-1-l)qb\quad(0\le l<P).
\]
Below height \(ua\) place \(Pq\) columns of \(u\)
horizontal tiles at \((pb+\Delta,0)\).
The inequalities \(d\ge P\) and \(t\lambda<a\) give \(ua\ge y_0\).
For each \(l\), place \(q\) columns of horizontal tiles from
\((X_l,ua)\) up to height \(u_l a\), followed by
\(E\) columns of \(t\) vertical tiles at \((X_l,u_l a)\).
Finish with \(q\) horizontal columns at
\((X_l+\Delta+\lambda,u_l a+tb)\) up to \(H_0\).
The lower and upper row counts are \(l(dt+1)\) and
\((P-1-l)(dt+1)\), respectively. The vertical grids have
disjoint height intervals, since \(tb<(dt+1)a\).
They are taken from right to left. At each height, the
unshifted intervals on the left and the shifted intervals on
the right leave room for the single possible extended
interval. This proves separation and containment.

Each left group has \(D\) tiles. Together with the bottom
grid they give \(DR\). Each right region, including its
share below \(ua\), gives \(ER\). The total is
\((D+PE)R=N\), by \(q=Pt\). All groups on a given side
have equal counts if that share is included. One can also
index the common bottom grid separately and subtract \(qu\)
from each right count.

For \(q=p\) it suffices that \(d\ge K\).
Cut off a strip of width \(da\) containing \(dR\)
vertical tiles. The remaining width is \((Q-1)b+x+\lambda\)
and its horizontal threshold is \(p-1\), with \(s\)
unchanged. We have \(s=P(p-1)\) and
\(st=(p-1)(m+1)\). Proposition~\ref{stairs} applies with
gain \(m+1=p-1\), since \(Pt\le(d+1)t\).
The loss from the smaller width is exactly offset by the
strip. This proves sufficiency of \eqref{other}.

\begin{example}\label{pulse}
Take \(p=9,\ q=8,\ s=16,\ t=4\) and \(a=17,\ b=35\).
Here \(K=1,\ j=3,\ e=1\).
The first line \eqref{three} fails twice, but \eqref{other}
holds. The two left and right parts just described give
\(19\cdot12+2\cdot17\cdot12=636\) tiles on a board of
size \(883\) by \(429\).
\end{example}

\section{Decision and verification}\label{decision}

We record a further exclusion test which does not search over the
possible numbers of low lines.

\begin{proposition}\label{extra}
Suppose \(m<q,\ e<m\). For \(N\) to fit it is necessary that
there exist an integer \(r\) with \(0\le r\le q-m\) such that
\begin{align}
 r(p-m-r)&\le e,\label{concave}\\
 \max(0,m+r-(d(q-m-r)+1)t)&\notag\\
 {}+\max(0,p-r-(dr+1)s)&\le e-(p-q)r.\label{linear}
\end{align}
The endpoint \(0\) may be removed if \(e<p-s\).
The endpoint \(q-m\) may be removed if
\(e-(p-q)(q-m)<q-t\). If
\(e=(p-q)(q-m)\) and \(q\nmid t\), one may also remove
the endpoint \(q-m\). When \(e=0\), \(N\) fits exactly
when \(p\mid s\) and \(m\le(d(q-m)+1)t\).
\end{proposition}
\begin{proof}
Use \eqref{budget}, \eqref{quadratic} and Lemma~\ref{charge}.
If \(t\ge q\), the first maximum is zero and if \(s\ge p\)
the second is zero. For the first endpoint use
Lemma~\ref{overlap}, since \(\delta\le e,\ \mu<m\).
For the second, \(w=0\). Apply the same lemma with axes
exchanged, since \(\mu\le e-(p-q)(q-m)\) and
\(\delta\le e<m\le p-r\). Both offsets are positive since
\(m>0\). At the second endpoint, if \(e=(p-q)(q-m)\),
both vacancy totals vanish. Apply Lemma~\ref{inflate} with
axes exchanged. At every height the sampled starts are a
multiple of the new horizontal threshold \(q\), by \eqref{prefix}.
Summing at phase zero yields \(q\mid R\), or \(q\mid t\).

If \(e=0\), \eqref{concave} requires \(r=0\) or \(p=q\)
and \(w=0\). In the latter case \(t\le s\) and \(st<pq\)
give \(t<q\), so this endpoint is excluded.
With \(r=0\), use Lemma~\ref{inflate}. Every cut is clean
and \(T=0\). Thus the sampled starts at every height are a
multiple of \(p\) by \eqref{prefix}. Their sum at phase zero
is \(Q\), giving \(p\mid s\). The capacity inequality follows
from \eqref{linear}, and Proposition~\ref{stairs} gives sufficiency.
\end{proof}

In \eqref{linear} replace the two maxima by the four inequalities
obtained by choosing either argument of each. After the permitted
endpoint deletions these linear tests give an integer interval.
The concave left side of \eqref{concave} is smallest at an
endpoint, so only two substitutions are needed.

\begin{proof}[Remaining cases of Theorem~\ref{unit}]
Assume \(e=1\). For \(e\ge m\) use
Proposition~\ref{base}. Otherwise, if \(s\ge p\) and
\(j\le1\), Corollary~\ref{capacity} decides the count.
Sections~\ref{unitproof} and~\ref{realize} treated the
other cases with \(s\ge p\).

It remains to consider \(s<p\) and \(m>1\).
When \(t<q\) apply Theorem~\ref{first}(2).
Otherwise \(p>q\) by our order convention.
If \(e\ge p-s\), use Proposition~\ref{frame}.
For \(e<p-s\), Proposition~\ref{extra} excludes \(r=0\).
As \(r(p-m-r)\le1\) and \(r\le q-m<p-m\),
we must have \(r=1,\ p-m=2,\ q=p-1\) and \(w=0\).
Hence \(\mu=\delta=0\), and Proposition~\ref{extra}
requires \(q\mid t\). Write \(t=vq\).
Then \(st=p(p-2)+1=q^2\), so \(vs=q\).
Lemma~\ref{charge} requires \(q\le(d+1)s\).
Conversely this inequality gives the staggered construction
in the exchanged order, with gain \(q\), quotient \(v\)
and remainder zero. All of these tests take polynomial bit time.
\end{proof}

\begin{proposition}\label{shortcut}
Keep the hypotheses of Proposition~\ref{extra}.
If \(t\ge q\), first exchange axes and types, using the gain
parameter \(p-q+m\) and swapping \(r,w\) and \(\mu,\delta\).
Thus \(t<q\) in the order now in use. Put
\(s=Kp+z,\ 0\le z<p,\ j=m-Kt\) in that order.
For a packing of \(N\) tiles we must have
\begin{equation}\label{shortdisjunction}
 d\mu\ge r+j\qquad\text{or}\qquad d\delta\ge p-z-r .
\end{equation}
In particular, in the original order if \(s\ge p\) and \(p>q\),
then \(de\ge\min(j,p-z)\).
\end{proposition}
\begin{proof}
Use \eqref{scaled}. For every column let
\(\Delta_i=dR+1-U_i-dV_i\), a nonnegative integer by
\eqref{simple}. Its vacancy count is \(t+q\Delta_i-V_i\).
Summing the deficits over the entire width gives
\[
 \sum_i\Delta_i=QD(dR+1)-DX-pdY=Dr+d\delta .
\]
Now sample columns modulo \(p\), so every \(\ver\) meets a
sample exactly once. The smaller sample size is \(dQ+K+1\)
with multiplicity \(p-z\), the other size one larger. We have
\[
 Y-(dQ+K+1)t=Er+j-d\mu
\]
by \eqref{orientation} and \eqref{budget}, recomputing
\(e=st-pm\) if the axes were exchanged.
Suppose \(d\mu<r+j\). Since \(t<q\), the sum of deficits is at
least \(dr+1\) on each smaller sample and at least \(dr\)
on every larger one. Thus \(p-z\le r+d\delta\).
For the final assertion \(r+d\delta\le de\) when \(p>q\)
by \eqref{budget}, and \(s\ge p\) requires \(t<q\).
\end{proof}

To use this test one can relax \(\mu,\delta\) to real numbers
in the necessary conditions. In each branch of
\eqref{shortdisjunction} take the larger of the existing and
new lower bounds for the corresponding variable in
\eqref{linear}, after multiplying both sides by \(d\).
This again gives a constant number of linear inequalities, so
\eqref{concave} still needs only the interval endpoints.
The separate endpoint deletions are retained. When exchanging
axes the interval for \(r\) is reflected by \(r\mapsto q-m-r\)
using the original \(q,m\).

\subsection{Removing a strip before the construction}\label{substrip}

A cut may help even when neither axis works directly. Here
\(m<q,\ e<m\) in the chosen order, so \(s,t>0\).
For a trial use either this order or the reversed one,
replacing the gain parameter \(m\) by \(p-q+m\) on reversal
and recomputing \(e=st-pm\) in the new notation. This trial
remainder can be negative.

\begin{proposition}\label{cut}
In the trial order take an integer \(0\le r\le q-m\) and put
\[
 P=p-r,\qquad M=m+r,\qquad
 f=st-PM=e-r(p-m-r).
\]
When \(f\ge0\), one may use
Proposition~\ref{stairs} on the parameters \(P,q,s,t,M,f\),
or Proposition~\ref{splitbuild} on these parameters with
\(t\le P\) in place of the order requirement.
A successful trial attains the original \(N\).
The existence of a successful trial of either kind is decidable
in polynomial bit time.
\end{proposition}
\begin{proof}
Write \(m_*,e_*,q_*\) for the values in the original
order, before either trial. In both orders \(q-m=q_*-m_*\).
In the original order \(f\le e_*\) since \(p\ge q\).
Reversing the axes and replacing \(r\) by \(q_*-m_*-r\)
exchanges the two factors in \(PM\), leaving \(f\) unchanged.
Consequently in \emph{both} trials
\[
 f\le e_*<m_*\le\min(P,M),\qquad M\le q .
\]
The upper bound here uses \(e_*\), even when the reversed
trial starts with negative \(e\).

Cut off a vertical strip of width \(dr a\) for \(dr\)
columns of \(R\) vertical tiles each. The remaining width is
\[
 (Q-r)b+x+r\lambda .
\]
Its remainder is less than \(a\), since \(r\le p-1\)
and \(x+(p-1)\lambda<a\). Its threshold is \(P\), and
the total correction at zero long sides is unchanged.
A gain of \(M\) on the remaining board thus suffices.
The proof of Proposition~\ref{splitbuild} uses the order
of thresholds only to ensure \(j\le z\) in the residue
calculation, which follows from \(t\le P\) with the new
parameters. The split test cannot succeed at \(M=q\),
since it needs \(K\ge1,\ j\ge2\) and
\(d(q-M)+1\ge K+j-1\).

For a search without enumeration restrict first to
\[
 f\ge0,\qquad M-f\le(d(q-M)+1)t.
\]
The second inequality is necessary for either construction.
Indeed, in the split case \(M=Kt+j\) and \(j\ge2\)
give \(M-f\le(K+j-1)t\). Both tests compare a monic
quadratic in \(r\) to zero, leaving a constant number of
integer intervals. Their endpoints use only integer square
roots, by completing the square.

If any such interval contains an \(r\) with \(t\mid M\),
take it. Since \(st=PM+f,\ 0\le f<P\), we have
\(K=\fl{s/P}=\fl{M/t}\), so \(M-f\le Kt\).
Otherwise \(K\) is constant on the interval,
\(z=s-KP\) and \(j=M-Kt\) are affine in \(r\),
and \(f\) is convex. Thus any success of either
\(f\ge j\) or \(f\ge P-z\) occurs also at an endpoint.
This exhausts the staggered tests. On an interval where
these fail, we have \(f<j\). Impose \(t\le P\),
\(K\ge1,\ K+1\ge j,\ d(q-M)+1\ge K+j-1\).
These are linear, and \(df\ge j\) again need only be
tested at the remaining endpoints. Since \(j>f\ge0\),
this last test forces \(f>0\).
\end{proof}

\begin{example}
With \(a=16,\ b=33,\ W=306,\ H=703\), the parameters are
\(p=7,\ q=6,\ s=2,\ t=15,\ m=4,\ e=2\).
Direct use of the staggered test fails in either direction.
In the transposed trial remove one strip unit, so
\(P=5,\ M=6,\ f=0\). Now \(K=3\) and the staggered test
succeeds with equality in the capacity condition.
The original board holds 406 tiles.
\end{example}

\subsection*{The certificate}
The record specifies an axis order and one of the constructions,
including its integer parameters. A verifier recomputes the
gcd reduction, all divisions, parameter identities and inequalities
from the five input numbers. It checks the construction's domain
and that its computed count is at least \(n\). It rejects malformed
records. A canonical implementation can fix an order of tests
and compare the record with its own choice. The record for a
larger count denotes the first \(n\) tiles in a fixed order.
The constructions prove soundness for arbitrary inputs on
which a record is accepted. In every exact class above a feasible
request passes, since the upper bound and a constructed count
agree. This is a claim of existence of one such packing for each
affirmative request. An arbitrary supplied placement need not
have this form.

For instance, to apply the two-count test first use the full
case and Proposition~\ref{base}. When a tile remains in question,
try the frame and the staggered test, allowing either choice
of axis and adjusting the gain parameter to the target count.
In the reverse direction this parameter is \(p-q+m\).
One may also use the split construction,
Proposition~\ref{cut}, and the exact tests and exclusions above. Failure to find a packing without
a corresponding exclusion leaves the last count undecided.

\subsection*{Access without expansion}
Ordinary grids use quotient and remainder. In Lemma~\ref{balanced}
with a vertical mark, read by rows. Each row has one singleton
and otherwise \(d\) copies per position. Its marked column is
\[
 \fl{\frac{\ce{j(1-\theta)}+J-1}{1-\theta}}-j ,
\]
by inverting the vertical prefix \(\ce{k(1-\theta)}\).
With a horizontal mark use columns and the marked row
\[
 \ce{\frac{\fl{i\theta}+J}{\theta}}-i-1 .
\]
The denominators are positive whenever the indicated mark
is used. Unmarked positions all have equal multiplicity.
Each of the repeated regions in Proposition~\ref{stairs}
has the same count, with its three grid sizes obtained directly
from its index.

For Proposition~\ref{splitbuild} one may order tiles by steps,
with each ordinary step worth \(dQ_0+1\) and each free level
worth \(Q_0\). The middle steps all have equal counts.
Their two lists of intervals are located by the formula for
\(i_l\) or by binary search. A prefix of the initial or final
intervals requires a sum of \(F_l\)'s or of \(t-G_l\)'s and
a count of intervening free levels. By the formulas for \(i_l\)
these are sums of affine floors over integer intervals, so
binary search on the interval number selects the step. Inside
a step consecutive horizontal columns have equal counts, and
each vertical tile is specified by position.

For completeness, the sum
\(\sum_{i=0}^{n'-1}\fl{(ui+v)/m'}\) for \(m'>0\)
first reduces \(u,v\) modulo \(m'\), summing their quotient
terms explicitly. With residues \(u,v\) put
\(y'=un'+v=m'k+r'\), \(0\le r'<m'\).
The reduced sum is zero if \(k=0\) or \(u=0\).
Otherwise it equals
\(\sum_{i=0}^{k-1}\fl{(m'i+r')/u}\), by counting for each
\(1\le j\le k\) the indices with \(ui+v\ge m'j\).
Thus successive moduli follow the Euclidean algorithm.
All parameters, counts and products have \(O(L)\) bits,
as do the sum arguments and intermediate values. The record
has a constant number of integers, and both verification and
access take polynomial bit time. A coordinate in original units
is obtained by undoing the axis order and multiplying by the
gcd. This also proves the certificate assertions in Section~1.

One can narrow the binary search for the split construction
to at most five indices. Read the initial intervals in reverse
traversal order or the final ones in traversal order, and put
\(A_0=D/(dz)>1\). The interval of zero-based index \(i\)
has between \(iA_0\) and \(iA_0+2\) ordinary steps. For the
initial ones this follows from the ceiling formula for \(F_i\),
with \(F_0=1\). For the final ones use
\(0\le t-jA_0=(de-j)/(dz)<1\).
Charging each intervening free level to the same interval
as in the original traversal adds at most one ordinary step's
cost. If \(B_0\) is the zero-based target offset divided by
the cost of one ordinary step, the index \(i\) satisfies
\[
 A_0 i(i-1)/2\le B_0<
 A_0 i(i+1)/2+3(i+1) .
\]
Hence for \(r_0=\fl{\sqrt{2B_0/A_0}}\) we have
\(r_0-3\le i\le r_0+1\). The same argument applies to
indexing grids if each horizontal column in a step is one
grid and each vertical tile is a singleton.

\section{Scope of the result}

The Lean 4 verification includes the line capacity equivalence,
the common change of lengths for the upper bound, the cap in the
two possible cases for \(d\), and the marked array giving
Proposition~\ref{base}'s lower count. Together these prove the
interval in Theorem~\ref{first}(1) with at most one undecided
copy count. The formalization also proves the exact result in
Proposition~\ref{symmetric}, including the 369- and 575-tile
examples. These statements are connected to the original
real-coordinate problem. The residue and order arguments
excluding the last tile, the general split construction, the last-phase replacement
and the complexity analysis are written proofs.

The sample equations charge a total deficit
across both axes. With more than one exceptional residue
the starts in two phases may interact through several different
levels. We have no proof that every optimum can always be
replaced by the constructions above. Beyond \eqref{domain} a
line can also have many changes in its additive term. A general
polynomial bound on the length of a packing certificate for
Problem~55 remains open.


\begin{thebibliography}{99}

\bibitem{Period}
N. Abdul-Hadi, \emph{Period reduction by full-column phases},
research note (2026),
\href{https://github.com/nazeeh111/open-mathematics/blob/597baed85614e610f80bcac11d902b985a6a011a/problems/14-pallet-loading/phase-peeling.md}{revision \texttt{597baed}}.

\bibitem{Uniform}
N. Abdul-Hadi, \emph{Uniform waste bounds and short certificates for pallet loading},
preprint (2026),
\href{https://github.com/nazeeh111/open-mathematics/blob/597baed85614e610f80bcac11d902b985a6a011a/problems/14-pallet-loading/pallet.tex}{revision \texttt{597baed}}.

\bibitem{TOPP}
E.~D. Demaine, J.~S.~B. Mitchell and J.~O'Rourke (eds.),
\emph{The Open Problems Project}, Problem 55, Pallet loading,
\url{https://topp.openproblem.net/p55}, accessed 26 December 2026.

\bibitem{Marenco}
J. Marenco, \emph{Column (and row) generation algorithms for the pallet
loading problem}, Discrete Optim. \textbf{59} (2026), 100927.
\href{https://doi.org/10.1016/j.disopt.2025.100927}{doi:10.1016/j.disopt.2025.100927}.

\bibitem{Minimum}
G.~H.~A. Martins and R.~F. Dell, \emph{The minimum size instance
of a Pallet Loading Problem equivalence class},
European J. Oper. Res. \textbf{179} (2007), 17--26.
\href{https://doi.org/10.1016/j.ejor.2006.03.009}{doi:10.1016/j.ejor.2006.03.009}.

\bibitem{Martins}
G.~H.~A. Martins and R.~F. Dell, \emph{Solving the pallet loading problem},
European J. Oper. Res. \textbf{184} (2008), 429--440.
\href{https://doi.org/10.1016/j.ejor.2006.11.012}{doi:10.1016/j.ejor.2006.11.012}.

\end{thebibliography}
\end{document}